\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\SR}{\mathrm{SR}}
\newcommand{\AR}{\mathrm{AR}}
\newcommand{\prank}{\mathrm{prank}}
\newcommand{\bias}{\mathrm{bias}}
\newcommand{\Orb}{\mathrm{Orb}}

\title[Pricing Finite Causal Observations]{Pricing Finite Causal Observations: Sharp Four-Query Adaptive Advantage, Exponential Separations, and Multi-Resolution Cubic Hierarchies}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
When two randomized Boolean programs on an ordered fair coin tape differ at causal distance $d$, how much can an observer learn from $M$ black-box queries under a random causal tree automorphism? We establish a quantitative theory pricing finite observations across adaptive, fixed sparse, and uniform-branching probe geometries. For balanced complement pairs $(P, 1 \oplus P)$ of arbitrary degree, we determine the exact sharp query bounds through $M = 4$: $F_1 = A_1 = F_2 = A_2 = 0$, $F_3 = A_3 \le 2d$ (sharp), and at $M = 4$ the exact onset of adaptive advantage, $F_4 \le 3d$ versus $A_4 \le \frac{11}{2}d$, both sharp (attained at $7$ bits, degree $6$), together with the same-program doubling law $F_4 = \frac{3}{2}h$, $A_4 \le 2F_4 = 3h$ ($h = \max_{i<j}|H_{ij}|$) and, for $h > 0$, a necessary and sufficient triple-moment characterization where adapting only query four suffices. On Ben Daniel's recursive family $(Q_k, Q'_k)$, adaptive recognition requires at most $4k$ queries versus at least $2^{k+1}$ fixed and exactly $2^{k+2}$ uniform queries, proving exponential adaptive soundness loss in general. On iterated balanced cubics $P_r = H_4^{\oplus r}$ (fixed degree $3$), exact query costs separate across all three geometries and two resolutions: $3^r, 3^r, 4^r$ for nonzero signal (with optimal $\TV = 2^{-(3^r-1)/2}$) and $6^r, 7^r, 8^r$ for certainty. Finally, an abstract-node orientation model yields a linear-exponent cubic strength barrier ($|I| \ge \log_2\log_2 m - O(1)$), and a $32$-Lipschitz parent-orbit certificate proves that balanced cubics of arbitrary length obey the sharper bound $\TV \le 4d$ on every four-query adaptive strategy whose splits lie in the last five tape times.
\end{abstract}

\maketitle

\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Two Programs, One Hidden Tree}

Let $X = (X_1, \dots, X_N)$ be independent fair coin flips arriving one at a time, and consider two randomized Boolean programs $P, Q : \{0,1\}^N \to \{0,1\}$. Even when both programs output a perfectly fair bit---so no single-run test on output distributions can tell them apart---they can differ sharply in \emph{when} and \emph{how} they commit to their answers. Ben Daniel~\cite{BenDaniel26Overview,BenDaniel26Complexity} measures this temporal distinction through the \emph{causal distance}
\begin{equation}
\label{eq:causal-dist}
d(P, Q) \;=\; \min_{\phi \in \Aut(T_N)} \Pr_{X \sim \mathrm{Unif}(\{0,1\}^N)}\!\bigl[P(X) \neq Q(\phi(X))\bigr],
\end{equation}
the dyadic case of Vershik's iterated metric~\cite{Vershik17} and adapted (bicausal) Wasserstein distance~\cite{Backhoff17,Bartl26}. Here $\Aut(T_N)$ is the automorphism group of the rooted depth-$N$ complete binary tree: an online recoding $\phi$ decides before coin $X_i$ arrives whether to copy or flip it, based only on earlier coins $X_1, \dots, X_{i-1}$ (equivalently, swapping left and right subtrees at internal nodes of $T_N$).

Now flip the perspective from coupling to \emph{observation}. Suppose an unknown orientation $\sigma \in \Aut(T_N)$ is chosen uniformly at random once, hiding the tree's left/right labels, and an observer can inspect the oriented program $P \circ \sigma$ at only $M$ leaf addresses. In his companion study of cubic programs~\cite{BenDaniel26Cubics}, Ben Daniel approximates $d(P, Q)$ by branching every live path at a fixed set $I \subseteq [N]$ of time positions and comparing the resulting tree-flip orbit laws $\nu_I(P), \nu_I(Q)$ in $1$-Wasserstein distance $W_I(P, Q) \le d(P, Q)$. More generally, any $\Aut(T_N)$-invariant $M$-query tester operates in one of three nested observation geometries:
\begin{enumerate}[leftmargin=*,nosep]
\item \emph{Uniform branching:} branch every live path at the same subset $I \subseteq [N]$ of times ($M = 2^{|I|}$ leaves).
\item \emph{Fixed sparse probes:} choose an arbitrary fixed tree of $M$ virtual leaf addresses in advance, independent of observed outputs.
\item \emph{Output-adaptive probes:} choose each next virtual leaf address dynamically using the outputs returned by previous queries.
\end{enumerate}
This turns causal distance into a concrete laboratory for a broader inverse-problem question: \emph{when two hidden programs sit at causal distance $d$, how steeply does the query price of detecting a difference ($\TV > 0$) or achieving certainty ($\TV = 1$) depend on the geometry of observation?}

\subsection{Three Concrete Phenomena Before the General Theory}

Three small examples illustrate the full landscape developed in this paper before any technical machinery is needed.

\emph{1.\ Blind singletons and the exact onset of adaptive advantage at $M = 4$.}
Take the $4$-bit balanced cubic $H_4 = \texttt{1110\,0000\,0101\,0111}$ and its negation $1 \oplus H_4$, which lie at causal distance $d = 1/4$. Every single leaf query sees a fair coin, every pair of queries sees independent fair coins, and every single-time uniform probe vanishes identically ($W_{\{t\}} = 0$ for all $t \in \{1,2,3,4\}$). Yet combining two times $\{3,4\}$ recovers the full distance $W_{\{3,4\}} = 1/4$, showing that probe scores are strongly non-submodular. Across \emph{every} balanced complement pair $(P, 1\oplus P)$ of arbitrary degree, this blindness persists through $M = 2$, and at $M = 3$ reacting to previous outputs still buys nothing ($F_3 = A_3 \le 2d$, sharp on $H_4$). Four queries is the exact threshold where adaptivity turns on: a fixed $4$-query test can never beat $3d$ (and equals $\frac{3}{2}h$ on any program, where $h$ is the largest triple correlation), whereas adapting just the fourth query can double the distinguishing signal on the very same program ($A_4 = 2F_4$, attained already by a $6$-bit balanced cubic) and reach $\frac{11}{2}d$ in general (attained at $7$ bits, degree $6$).

\emph{2.\ Exponential collapse from fixed to adaptive certainty.}
On Ben Daniel's recursive family $(Q_k, Q'_k)$ on $2k+2$ bits (causal distance $d_k = 2^{-k-1}$, degree $k+2$), no strategy---even output-adaptive---can obtain any signal in fewer than $k+2$ queries. Yet to decide $Q_k$ versus $Q'_k$ with certainty ($\TV = 1$), an output-adaptive observer needs at most $4k$ queries (spending four queries per recursive level to spot which half is constant and descend into the active half), whereas every fixed observer must spend at least $2^{k+1}$ queries and uniform branching requires $2^{k+2}$. Because $Q'_k$ is equivalent to $1 \oplus Q_k$ whenever $k$ is odd, any universal adaptive soundness inequality $\TV \le C(M)\,d$ must lose an exponential factor $C(M) = 2^{\Omega(M)}$.

\emph{3.\ Six exact prices for the same degree-$3$ object.}
What happens if we hold algebraic complexity completely fixed at degree $3$? Taking the XOR of $r$ independent copies $P_r = H_4^{\oplus r}$ keeps the program cubic for every $r$ (at causal distance $4^{-r}$), yet splits the exact query cost cleanly across both observation geometry and required resolution: detecting \emph{any} nonzero signal costs $3^r$ adaptive, $3^r$ fixed sparse, or $4^r$ uniform queries (with optimal $3^r$-query $\TV = 2^{-(3^r-1)/2}$), whereas perfect certainty costs $6^r$ adaptive, $7^r$ fixed sparse, or $8^r$ uniform queries. Already at $r = 3$ ($12$ bits, $d = 1/64$), seeing a faint $\TV = 1/8192$ signal takes $27$ leaves, while knowing for sure takes $216$ adaptive, $343$ fixed, or $512$ uniform leaves.

\subsection{Main Results and Reader's Guide}
\label{sec:roadmap}

Our results organize into four self-contained pillars, summarized in Table~\ref{tab:summary}. Sections~\ref{sec:onset}--\ref{sec:cubics} are proved analytically by hand (with finite base cases and extremizers verified in exact rational arithmetic and Lean~4); Section~\ref{sec:barrier} combines our algebraic reductions with Moshkovitz--Zhu's binary trilinear slice-rank theorem~\cite{MoshkovitzZhu26} and an exact integer/rational parent-orbit certificate for the last five tape times. Throughout, we separate four verification tiers explicitly: (i)~analytic hand proofs audited across models, (ii)~pure-stdlib zero-float Python verification (\texttt{verifiers/\allowbreak verify\_\allowbreak causal\_\allowbreak probe\_\allowbreak pricing.py}, $7$ suites and $9$ injected falsehood mutants), (iii)~exact integer/rational NumPy verification of the terminal-window cubic certificate (\texttt{verifiers/\allowbreak verify\_\allowbreak terminal\_\allowbreak window.py}, $66{,}915$ five-time forms and $2$ negative controls), and (iv)~zero-import Lean~4.37.1 kernel formalization (\texttt{lean/Verify.lean}, $8$ guarded declarations on finite sign corners, local vertex estimates, and named witnesses; zero \texttt{sorry}, zero \texttt{native\_decide}).

\begin{table}[htbp]
\centering
\caption{Summary of exact query prices, sharp constants, and verification tiers. Here $d = d(P, 1\oplus P)$, $h = \max_{i<j}|H_{ij}|$, and $F_M, A_M$ denote the optimal fixed and output-adaptive transcript total variation at $M$ queries.}
\label{tab:summary}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.26\textwidth} >{\raggedright\arraybackslash}p{0.33\textwidth} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}p{0.14\textwidth} @{}}
\toprule
Result & Sharp statement & Witness / scale & Verification \\
\midrule
Onset of adaptive advantage (Thms.~\ref{thm:2d}, \ref{thm:sharp-four}) & $F_1=A_1=F_2=A_2=0$, $F_3=A_3\le 2d$, $F_4\le 3d$, $A_4\le \tfrac{11}{2}d$ (all sharp) & $4$-bit cubic ($3d$); $7$-bit deg-$6$ ($\tfrac{11}{2}d$) & Analytic + Lean~4 + Python \\
Odd final four-leaf blocks (Cor.~\ref{cor:odd-blocks}) & Balanced $P$: $d_P = \tfrac{1}{2}d_G$, $A_4(P) = \tfrac{1}{8}A_4(G) \le \tfrac{11}{8}d_P$ (sharp) & $9$-bit deg-$6$ ($d=\tfrac{1}{64}$, $A_4=\tfrac{11}{512}$) & Analytic + Python \\
Same-program doubling (Thm.~\ref{thm:doubling}) & $F_4=\tfrac{3}{2}h$, $A_4\le 2F_4=3h$; for $h>0$, iff $\exists r<l<t$: $H_{rl}=-H_{rt}$, $|H_{rl}|=|H_{lt}|=h$ & $6$-bit cubic ($d=\tfrac{1}{4}$, $h=\tfrac{1}{8}$, $2\times$ ratio) & Analytic + Lean~4 + Python \\
Exponential separation on $(Q_k, Q'_k)$ (Thm.~\ref{thm:recursive}) & First signal $\ge k+2$ (comb $\TV=2^{-k}$); certainty $\le 4k$ adapt., $\ge 2^{k+1}$ fixed, $2^{k+2}$ unif. & $2k+2$ bits, deg $k+2$, $d = 2^{-k-1}$ ($k\ge 1$) & Analytic + Lean~4 ($k=1$) + Python ($k\le 4$) \\
Balanced cubics $P_r = H_4^{\oplus r}$ (Thm.~\ref{thm:iterated}) & $\TV>0$: $3^r, 3^r, 4^r$ ($\max \TV_{3^r} = 2^{-(3^r-1)/2}$); $\TV=1$: $6^r, 7^r, 8^r$ & $4r$ bits, fixed deg $3$, $d = 4^{-r}$ & Analytic + Python ($r\le 2$, $32{,}760$ seqs) \\
Cubic strength barrier (Thm.~\ref{thm:strength-barrier}) & $\sigma_{\mathrm{Bool}}(B) \le 20\log_2(1/\bias(B))$; fixed $1+\tfrac{\sigma}{10}-2\log_2\tfrac{2}{\rho}$, adapt.\ $1+\tfrac{\sigma}{20}-\log_2\tfrac{2}{\rho}$ & $0<\rho\le 2$; unif.\ $|I| \ge \log_2\log_2 m - O(1)$ & Analytic + \cite{MoshkovitzZhu26} + Python \\
Sparse vs.\ uniform & $O(k)$ vs.\ $2^{k+1}$ on $(Q_k, Q'_k)$; $4$-leaf vs.\ $8$-leaf on $6$-bit cubics & $(F_6, G_6)$ ($22/22$ $|I|\le 2$ null, $I=\{3,4,6\}$ $\TV=\tfrac{3}{4}$) & Analytic + Python \\
Terminal-window cubic $4d$ (Thm.~\ref{thm:terminal-window}) & Any $N$-bit balanced cubic, splits in last $5$ times: $\TV \le 4d$ (sharp) & $66{,}915$ forms, $K\le 5$; $Q_1$ + dummy bits & Analytic + integer Python \\
\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}[leftmargin=*,nosep]
\item \textbf{Exact onset and magnitude of adaptive advantage (Section~\ref{sec:onset}):} For balanced complement pairs $(P, 1\oplus P)$, adaptivity cannot help at $M \le 3$ ($F_1=A_1=F_2=A_2=0$, $F_3=A_3=h\le 2d$), and $M = 4$ is the exact onset of adaptive advantage. On the same program, $F_4 = \frac{3}{2}h$ and $A_4 \le 2F_4 = 3h$ with an exact necessary and sufficient condition for $2\times$ doubling under which adapting only the fourth query suffices (attained by a $6$-bit balanced cubic). Relative to causal distance, $F_4 \le 3d$ while $A_4 \le \frac{11}{2}d$, proved via a simultaneous path-interpolation and dimension-free vertex-rounding representation and matched sharply by a $7$-bit degree-$6$ extremizer.
\item \textbf{Exponential adaptive advantage and soundness loss (Section~\ref{sec:recursive}):} On Ben Daniel's recursive family $(Q_k, Q'_k)$ on $2k+2$ bits ($d_k = 2^{-k-1}$, minimum orbit degree $k+2$), every policy---even output-adaptive---needs at least $k+2$ queries for any signal (attained by a fixed comb with $\TV = 2^{-k}$), whereas perfect recognition costs at most $4k$ adaptive queries (tightening $4k+1$ via an optimal $4$-query base tree at $k=1$) against at least $2^{k+1}$ fixed queries and exactly $2^{k+2}$ uniform queries. For odd $k$ these are balanced complements, proving that the universal adaptive soundness loss $\mathrm{TV}/d$ must grow exponentially in $M$.
\item \textbf{Two-resolution, three-geometry cubic hierarchy (Section~\ref{sec:cubics}):} On the iterated balanced cubics $P_r = \bigoplus_{i=1}^r H_4(x^{(i)})$ (which remain degree $3$ for every $r$, with $d(P_r, 1\oplus P_r) = 4^{-r}$), the exact query thresholds separate cleanly across all three geometries and both resolutions: $(3^r, 3^r, 4^r)$ for $\TV > 0$---with exact adaptive and fixed ceiling $\max \TV_{3^r} = 2^{-(3^r-1)/2}$---versus $(6^r, 7^r, 8^r)$ for certainty.
\item \textbf{Orientation indexing, linear cubic strength barrier, and terminal-window cubic rigidity (Section~\ref{sec:barrier}):} We show that abstract-node orientation indexing avoids a degree-$6$ multiplexer blowup while preserving diagonal specialization, prove the characteristic-$2$ bridge $\frac{1}{3}\prank(T_F) \le \sigma_{\mathrm{Bool}}(F) \le \prank(T_F)$ to upgrade fixed ($M \ge 1 + \sigma/10 - 2\log_2(2/\rho)$) and adaptive ($M \ge 1 + \sigma/20 - \log_2(2/\rho)$) cubic-probe barriers to linear exponent, establish an explicit discovery counterexample killing fresh-suffix singleton correlations $C_t$, and prove via a $32$-Lipschitz parent-orbit certificate across all $66{,}915$ five-time forms that every balanced cubic of arbitrary length satisfies $\TV \le 4d$ on four-query adaptive strategies splitting within the last five tape times.
\end{enumerate}

\subsection{Related Work and Priority Boundaries}
\label{sec:related}

Causal distance on binary trees sits at the junction of Vershik's filtration theory~\cite{Vershik17}, adapted optimal transport~\cite{Backhoff17,Bartl26}, and Boolean isomorphism testing under permutation groups~\cite{AlonBlais10,BabaiChakraborty08}. The complexity-theoretic framework is developed in Ben Daniel's overview~\cite{BenDaniel26Overview} (also \texttt{arXiv:2612.12703}) and companion papers on general circuits~\cite{BenDaniel26Complexity}, quadratics~\cite{BenDaniel26Quadratics}, cubics~\cite{BenDaniel26Cubics}, and ranks/cuts/queries~\cite{BenDaniel26Ranks}. Our recursive family $(Q_k, Q'_k)$ is Ben Daniel's construction from~\cite[§5.2, Cor.~3]{BenDaniel26Ranks}; our uniform probe model $\nu_I$ is~\cite[§12.3]{BenDaniel26Cubics}; and the multiplicativity of chirality $d(P, 1\oplus P)$ under disjoint XOR is reported in~\cite[§6.5, citing Ref.~62]{BenDaniel26Overview}.

Section~6.8 of~\cite{BenDaniel26Overview} summarizes four working manuscripts (Refs.~65--68, listed on p.~6 of~\cite{BenDaniel26Overview} as unposted at v1) on property testing under $\Aut(T_N)$: rank--query duality and $\Theta(\log N)$ versus $\Theta(N)$ adaptive/non-adaptive testing of causal $1$-juntas (Ref.~65), single-jump thresholds (Ref.~66), tolerant halfspace testing and one-sided barriers (Ref.~67), and passive random versus chosen queries (Ref.~68). Our results address distinct two-program distinguishing questions (sharp $M=4$ constants $3d$ vs.\ $\frac{11}{2}d$, the same-program $2\times$ doubling characterization, exponential $4k$ vs.\ $2^{k+1}$ separation on $(Q_k, Q'_k)$, the exact $3^r/3^r/4^r$ vs.\ $6^r/7^r/8^r$ cubic hierarchy, and the last-five-times cubic $4d$ theorem); we have not examined the unposted manuscripts Refs.~62 and 65--68 beyond the summaries in~\cite{BenDaniel26Overview}.

\section{Observation Models, Soundness, and Triple-Moment Reduction}
\label{sec:models}

Let $T_N$ be the complete rooted binary tree of depth $N$, with leaves identified with $\{0,1\}^N$ (first bit most significant, time $1$ at the root). For $P : \{0,1\}^N \to \{0,1\}$, let $f = (-1)^P \in \{-1, +1\}^{\{0,1\}^N}$ and write $\Orb(P) = \{P \circ \sigma : \sigma \in \Aut(T_N)\}$.

\begin{definition}[Virtual-address causal probe model]
\label{def:probe-model}
An unknown orientation $\sigma \sim \mathrm{Unif}(\Aut(T_N))$ is drawn once. An \emph{$M$-query output-adaptive probe} $\mathcal{A}$ requests virtual leaf addresses $a^{(1)}, \dots, a^{(M)} \in \{0,1\}^N$ sequentially, receiving $b_k = (P \circ \sigma)(a^{(k)})$, where $a^{(k)}$ depends only on previous outputs $(b_1, \dots, b_{k-1})$, prior virtual addresses, and optional independent private randomness $\xi$. Equivalently, starting from a uniform tape $X^{(1)}$, each new virtual address $a^{(k)}$ chooses a prior leaf $a^{(j^*)}$ with longest common prefix $\ell = \mathrm{lcp}(a^{(j^*)}, a^{(k)}) < N$, splits at time $t_k = \ell + 1$ by copying bits $< t_k$, flipping bit $t_k$, and drawing an independent uniform suffix on bits $> t_k$; exact duplicate addresses return cached outputs.
\begin{itemize}[leftmargin=*,nosep]
\item A \emph{fixed sparse probe} fixes $(a^{(1)}, \dots, a^{(M)})$ in advance (no output dependence).
\item A \emph{uniform probe} branches every live path at the same subset $I \subseteq [N]$ of times ($M = 2^{|I|}$ leaves).
\end{itemize}
Write $F_M(P, Q)$ and $A_M(P, Q)$ for the supremum of $\TV(\mathcal{A}(P), \mathcal{A}(Q))$ over fixed and output-adaptive $M$-query probes, respectively, and abbreviate $F_M(P) = F_M(P, 1\oplus P)$, $A_M(P) = A_M(P, 1\oplus P)$.
\end{definition}

Because $\Aut(T_N)$ acts transitively on $M$-tuples of leaves with any given pairwise longest-common-prefix matrix, Definition~\ref{def:probe-model} captures \emph{every} $\Aut(T_N)$-invariant $M$-query oracle algorithm. By contrast, choosing branch times from \emph{raw physical prefix bits} breaks $\Aut(T_N)$-invariance: for $P(x_1, x_2) = x_1 x_2$ and $Q(x_1, x_2) = (1\oplus x_1)x_2$, $d(P, Q) = 0$, yet the raw-prefix observable that returns the tagged sorted pair of outputs at both suffixes when physical $x_1 = 0$ and the tagged single output when $x_1 = 1$ yields $\TV = 3/4 > 0$ (and always querying the opposite branch without branch tags still yields $\TV = 1/2$).

\begin{proposition}[Fixed vs.\ adaptive soundness and transcript forcing]
\label{prop:soundness}
Let $P, Q : \{0,1\}^N \to \{0,1\}$ have causal distance $d = d(P,Q)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
\item Every fixed $M$-query probe satisfies $\TV(\mathcal{T}(P), \mathcal{T}(Q)) \le M d$, and every uniform probe $I$ satisfies $W_I(P, Q) \le d$.
\item Every output-adaptive $M$-query probe satisfies $\TV(\mathcal{A}(P), \mathcal{A}(Q)) \le \min\{1, (2^M - 1)d\}$. Equality holds at $M = 2$ for $P = x_1$, $Q = x_1 \lor x_2$ ($d = 1/4$, $\TV = 3/4 = 3d$), and $\TV \le M d$ already fails for balanced degree-$3$ cubics at $M = 3$ ($d = 1/8$, $\TV = 1/2 > 3d$).
\item For any deterministic output-adaptive policy $\mathcal{A}$ and any transcript $y \in \{0,1\}^M$, let $\mathcal{T}(y)$ be the fixed $M$-leaf virtual schedule obtained by feeding $y$ into $\mathcal{A}$. Then pointwise on $\Aut(T_N)$,
\begin{equation}
\label{eq:event-id}
\{\sigma \in \Aut(T_N) : \mathcal{A}(P \circ \sigma) = y\} \;=\; \{\sigma \in \Aut(T_N) : \mathcal{T}(y)(P \circ \sigma) = y\},
\end{equation}
so $\Pr[\mathcal{A}(P) = y] = \Pr[\mathcal{T}(y)(P) = y]$ under $\mathcal{T}(y)$'s unconditioned Haar law.
\end{enumerate}
\end{proposition}

\begin{proof}
(a)~Under an optimal causal coupling $\phi$ with $\Pr[P(X) \neq Q(\phi(X))] = d$, every fixed virtual leaf has uniform marginal tape, so union bound over $M$ leaves gives $\TV \le M d$; averaging leaf disagreements gives $W_I \le d$.

(b)~Condition on the policy seed $\xi$ and pre-sample one virtual address for every node of the binary output-history tree (at most $2^M - 1$ nodes). Each node has a fixed path of splits from the root and hence a uniform marginal tape. Applying the same optimal automorphism $\phi$ to all $2^M - 1$ nodes simultaneously preserves every fresh-suffix split kernel; if the two adaptive transcripts diverge, some node of the history tree disagrees, which occurs with probability at most $(2^M - 1)d$ by the union bound. Averaging over $\xi$ yields (b). Sharpness at $M=2$ uses $P = x_1$, $Q = x_1 \lor x_2$ ($d = 1/4$), splitting at $t=2$ after output $0$ and at $t=1$ after output $1$: the transcript laws are $(2,0,2,0)/4$ and $(0,1,1,2)/4$, giving $\TV = 3/4 = 3d$. At $M=3$, the balanced cubics $P = \texttt{1110101011100000}$ and $Q = \texttt{1111101011000000}$ have $d = 1/8$; splitting at $2$ if $a=0$ else $3$ to get $(Y,b)$, then flipping bit $4$ on $X$ if $a=b$ else on $Y$, yields $\TV = 1/2 > 3/8$.

(c)~By induction on $k = 1, \dots, M$, $(P \circ \sigma)(a^{(j)}) = y_j$ for all $j < k$ forces $\mathcal{A}$'s $k$-th address to equal $\mathcal{T}(y)$'s $k$-th address.
\end{proof}

Now specialize to a \emph{balanced complement pair} $(P, 1\oplus P)$, where $\E[f] = 0$. For $t \in [N]$, let $K_t$ be the self-adjoint sibling-averaging operator $(K_t u)(x) = \E[u(Y) \mid X = x]$, where $Y$ splits from $x$ at time $t$ with a fresh uniform suffix. Define the upper-triangular \emph{triple-moment table}
\begin{equation}
\label{eq:H-def}
H_{r, l}(P) \;=\; \E_{X}\!\bigl[f(X)\,(K_r f)(X)\,(K_l f)(X)\bigr], \qquad 1 \le r < l \le N.
\end{equation}
Let $h(P) = \max_{1 \le r < l \le N} |H_{r,l}(P)|$ (with empty maximum $0$).

\begin{lemma}[Four-query triple-moment reduction]
\label{lem:reduction}
For any balanced $P : \{0,1\}^N \to \{0,1\}$ with $N = 1$, symmetry gives $F_M(P) = A_M(P) = 0$ for all $M$. For $N \ge 2$ and $1 \le r < l \le N$, write $a = H_{r,l}$ and let $\mathcal{C}_{r,l}$ be the set of triples $(x, y, z)$ from the four fourth-leaf placements relative to the three-leaf shape $A \mid (B, C)$ (shallow split $r$, deep split $l$):
\begin{enumerate}[leftmargin=*,nosep]
\item before the root ($h < r$): $(H_{h,r}, H_{h,r}, H_{h,l})$;
\item off the singleton $A$ ($h > r$, including $h = l$): $(H_{r,h}, H_{r,h}, a)$;
\item on the pair side between $r$ and $l$ ($r < h < l$): $(H_{r,h}, H_{r,h}, H_{h,l})$;
\item off $B$ or $C$ after $l$ ($h > l$): $(H_{r,h}, a, H_{l,h})$ or $(a, H_{r,h}, H_{l,h})$.
\end{enumerate}
Define
\begin{align*}
E_{rl} &= \max_{(x,y,z)\in\mathcal{C}_{r,l}} \max\{|a|,\, |x + y + z|\}, &
D_{rl} &= \max_{(x,y,z)\in\mathcal{C}_{r,l}} \max\{|a|,\, |-x - y + z|\}, \\
O_{rl} &= \max_{(x,y,z)\in\mathcal{C}_{r,l}} \max\{|a|,\, |x - y - z|\},
\end{align*}
and for each first split time $s \in [N]$,
\[
L_s = \max\!\Bigl\{\max_{r < s}(E_{rs} + D_{rs}),\ \max_{l > s}(E_{sl} + O_{sl})\Bigr\}, \qquad
R_s = \max\!\Bigl\{\max_{r < s} 2 O_{rs},\ \max_{l > s}(D_{sl} + O_{sl})\Bigr\}
\]
(ignoring empty alternatives). Then $F_1(P) = A_1(P) = F_2(P) = A_2(P) = 0$, $F_3(P) = A_3(P) = h(P)$, and
\begin{equation}
\label{eq:A4-formula}
A_4(P) \;=\; \frac{1}{4}\max_{s \in [N]}\bigl(L_s + R_s\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By convexity of $\TV$, an optimal deterministic policy exists; by data processing and cache simulation, we may restrict to strict-distinct-leaf schedules (splitting into an occupied branch is a mixture over empty sibling subtrees and duplicate leaves, neither of which increases maximum deterministic $\TV$). On any frozen schedule $\mathcal{T}$ of $M$ leaves, let $\mu_{\mathcal{T}}$ be the law of $(f(X^{(1)}), \dots, f(X^{(M)})) \in \{\pm 1\}^M$. Complementation negates odd Walsh coefficients and preserves even ones, so for every transcript $u \in \{\pm 1\}^M$,
\[
\Pr[\mathcal{T}(P) = u] - \Pr[\mathcal{T}(1\oplus P) = u]
\;=\; \frac{2}{2^M}\sum_{\substack{S \subseteq [M] \\ |S|\text{ odd}}} \Bigl(\prod_{j \in S} u_j\Bigr)\,\hat{\mu}_{\mathcal{T}}(S).
\]
Every singleton moment vanishes by balance ($\E[f] = 0$), forcing $F_M = A_M = 0$ for $M \le 2$. At $M = 3$, only the full triple moment $H_{r,l}$ survives, giving $|\Pr[\mathcal{T}(P)=u] - \Pr[\mathcal{T}(1\oplus P)=u]| = |H_{r,l}|/4$ and hence $F_3 = A_3 = h(P)$ via~\eqref{eq:event-id}.

At $M = 4$ ($N \ge 2$), for any fixed three-bit history $(u_A, u_B, u_C)$ and frozen fourth-leaf schedule $\mathcal{T}$, the four surviving odd moments are $a = H_{r,l}$ and $(x, y, z) = (T_{ABD}, T_{ACD}, T_{BCD}) \in \mathcal{C}_{r,l}$. Write $B = u_A u_B x + u_A u_C y + u_B u_C z$ and let $p(u), q(u)$ denote the transcript probabilities under $P$ and $1 \oplus P$. Since $\mathcal{T}$ cannot depend on $u_D$,
\[
\frac{1}{2}\sum_{u_D \in \{\pm 1\}} \bigl|p(u) - q(u)\bigr|
\;=\; \frac{1}{16}\sum_{u_D \in \{\pm 1\}} \bigl|a\,u_A u_B u_C + u_D B\bigr|
\;=\; \frac{1}{8}\max\{|a|,\, |B|\}.
\]
Summing over the $8$ histories $(u_1, u_2, u_3)$, applying global sign symmetry $u \mapsto -u$, and grouping by whether $u_1 = u_2$ ($L_s$) or $u_1 \neq u_2$ ($R_s$) and whether query~$3$ splits before $s$ (pairing leaves $1, 2$) or after $s$ (pairing leaf $3$ with leaf $1$ or $2$) produces~\eqref{eq:A4-formula}.
\end{proof}

\section{Exact Onset and Magnitude of Adaptive Advantage}
\label{sec:onset}

\subsection{Universal Triple-Moment Bound and Exact Fixed/Adaptive Onset}

\begin{theorem}[Universal $2d$ triple-moment bound]
\label{thm:2d}
For every balanced Boolean program $P : \{0,1\}^N \to \{0,1\}$ of arbitrary degree and all $1 \le r < l \le N$,
\[
|H_{r,l}(P)| \;\le\; 2\,d(P, 1\oplus P).
\]
Consequently, $F_3(P) = A_3(P) \le 2d$ and $F_4(P) \le 3d$, and both constants are sharp.
\end{theorem}

\begin{proof}
Let $\phi \in \Aut(T_N)$ attain $\Pr[f \neq g] = d$ where $g = -f \circ \phi$, and put $B = \{x : f(x) \neq g(x)\}$. Partition $\{0,1\}^N$ into depth-$r$ blocks $c$ with sibling $s = \mathrm{sib}(c)$ and mismatch density $\delta(c) = \Pr[X \in B \mid X \in c]$. For $a \in \{f, g\}$, let $m^a(c) = \E[a(X) \mid c]$ and $G^a(c) = \E[a(X)a(Y) \mid X \in c]$ with $Y$ the $l$-split of $X$. Then $H_{r,l}(a) = \E_c[m^a(\mathrm{sib}\,c)\,G^a(c)]$ and $H_{r,l}(g) = -H_{r,l}(f)$, so $2 H_{r,l}(f) = H_{r,l}(f) - H_{r,l}(g)$. Using $xy - x'y' = \frac{1}{2}[(x-x')(y+y') + (x+x')(y-y')]$ with $e = m^f - m^g$, $\varepsilon = G^f - G^g$, $\bar{m} = (m^f+m^g)/2$, and $\bar{G} = (G^f+G^g)/2$,
\[
2 H_{r,l}(f) \;=\; \E_c\bigl[e(\mathrm{sib}\,c)\,\bar{G}(c) + \bar{m}(\mathrm{sib}\,c)\,\varepsilon(c)\bigr].
\]
We have $|e(c)| \le 2\delta(c)$, $|\varepsilon(c)| \le 4\delta(c)$ (since $Y$ also has uniform marginal on $c$), and $\E_c[e(c)] = \E[f] - \E[g] = 0$. Partitioning $c$ into depth-$(l-1)$ sub-blocks $w$ with depth-$l$ child means $x_w, y_w \in [-1,1]$, the elementary inequality $x_w y_w \ge |x_w + y_w| - 1$ (since $(1 \pm x_w)(1 \pm y_w) \ge 0$, formalized in \textup{\texttt{pair\_corr\_scaled\_lower}}) and Jensen's inequality yield $G^a(c) = \E_w[x_w y_w] \ge 2|m^a(c)| - 1$, hence $1 - \bar{G}(c) \le 2 - 2|\bar{m}(c)|$. Subtracting the constant $1$ from $\bar{G}(c)$ (valid since $\E_c[e] = 0$) and re-indexing $c \leftrightarrow \mathrm{sib}(c)$ in the first term gives
\[
|2 H_{r,l}(f)| \;\le\; \E_c\!\Bigl[\delta(c)\bigl(2(1 - \bar{G}(\mathrm{sib}\,c)) + 4|\bar{m}(\mathrm{sib}\,c)|\bigr)\Bigr] \;\le\; \E_c[4\delta(c)] \;=\; 4d.
\]
Hence $|H_{r,l}| \le 2d$ and $F_3 = A_3 = h \le 2d$. By Theorem~\ref{thm:doubling} below, $F_4 = \frac{3}{2}h \le 3d$. Sharpness of both $2d$ and $3d$ is attained on $H_4 = \texttt{1110000001010111}$ ($d = 1/4$, $H_{3,4} = 1/2 = 2d$, $F_4 = 3/4 = 3d$).
\end{proof}

\subsection{Same-Program Adaptive Doubling}

\begin{theorem}[Exact four-query adaptive advantage on the same program]
\label{thm:doubling}
For every balanced Boolean program $P : \{0,1\}^N \to \{0,1\}$ with $h = h(P)$,
\[
F_3(P) = A_3(P) = h, \qquad F_4(P) = \frac{3}{2}h, \qquad A_4(P) \le 3h = 2 F_4(P).
\]
Moreover, for $h > 0$, the following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,nosep]
\item $A_4(P) = 2 F_4(P)$;
\item some policy adapting only the fourth query attains $2 F_4(P)$;
\item there exist $1 \le r < l < t \le N$ such that $H_{r,l} = -H_{r,t}$ and $|H_{r,l}| = |H_{l,t}| = h$.
\end{enumerate}
Equality is attained already by a $6$-bit balanced cubic ($d = 1/4$, $h = 1/8$, $F_4 = 3/16$, $A_4 = 3/8$).
\end{theorem}

\begin{proof}
For any fixed $4$-leaf schedule with triple moments $c = (c_1, c_2, c_3, c_4) \in [-h, h]^4$, Walsh inversion gives $\TV = \E_{u \in \{\pm 1\}^4}|\sum_{i=1}^4 c_i v_i|$ where $v_i = (\prod_{j=1}^4 u_j)u_i$. Since $u \mapsto v$ is an involution on $\{\pm 1\}^4$, the $v_i$ are independent fair signs. By convexity on $[-h, h]^4$, the maximum is attained at the $16$ corners $(\pm h)^4$, each giving $h\,\E|\sum_i v_i| = \frac{24}{16}h = \frac{3}{2}h$ (formalized in \textup{\texttt{doubling\_fixed\_four\_corners}}). Uniform branching at a maximizing pair $(r, l)$ sets all four triple moments equal to $H_{r,l}$, attaining $F_4 = \frac{3}{2}h$.

By Lemma~\ref{lem:reduction}, every adaptive history score is at most $3h$, so $A_4 \le 3h = 2 F_4$. For $(1) \Rightarrow (3)$, equality forces every one of the $8$ histories to score $3h$. Taking $u_1 \neq u_2$ (and setting $u_3$ opposite its paired partner if query~$3$ splits after $s$) always produces a history with $u_B \neq u_C$. On such a history, placements (1)--(3) in Lemma~\ref{lem:reduction} cancel equal moments and score at most $h < 3h$; placement~(4) scores $\max\{|H_{r,l}|, |H_{r,t} - H_{r,l}| + |H_{l,t}|\}$ for some $t > l$, which equals $3h$ iff $H_{r,l} = -H_{r,t}$ and $|H_{r,l}| = |H_{l,t}| = h$.

For $(3) \Rightarrow (2)$, fix the first three queries: start at $B$, split $C$ off $B$ at $l$, and split $A$ off $B$ at $r$ (shape $A \mid (B, C)$), writing $a = H_{r,l}$ and $b = H_{l,t}$. For query~$4$: if $u_A = u_B = u_C$, split off $A$ at $l$ (score $|3a| = 3h$); if $u_B = u_C \neq u_A$, split off $A$ at $t$ (score $|-2H_{r,t} + a| = 3h$); if $u_B \neq u_C$, split at $t$ off whichever of $\{B, C\}$ agrees with $A$ if $ab > 0$, or disagrees with $A$ if $ab < 0$ (score $|2 u_A u_B a \pm b| = 3h$). The implication $(2) \Rightarrow (1)$ is immediate.

The $6$-bit balanced cubic
\[
\texttt{11000000100110101100101010010000\,11110000111100001111101011111010}
\]
has $d = 1/4$, $h = 1/8$, and $(H_{2,4}, H_{2,6}, H_{4,6}) = (1/8, -1/8, 1/8)$, attaining $F_4 = 3/16$ and $A_4 = 3/8 = 2 F_4$ (formalized in \textup{\texttt{double6\_cubic\_witness\_exact}}).
\end{proof}

\subsection{The Sharp Universal Four-Query Bound \texorpdfstring{$A_4 \le \frac{11}{2} d$}{A\_4 <= (11/2) d}}

Combining Theorem~\ref{thm:2d} ($h \le 2d$) with Theorem~\ref{thm:doubling} ($A_4 \le 3h$) immediately yields $A_4 \le 6d$ across all degrees (improving $(2^4 - 1)d = 15d$). Retaining cross-moment compatibility lowers the constant to the exact optimum $\frac{11}{2}$.

\begin{theorem}[Sharp four-query adaptive bound over all degrees]
\label{thm:sharp-four}
For every balanced Boolean program $P : \{0,1\}^N \to \{0,1\}$ of arbitrary degree,
\begin{equation}
\label{eq:11-2}
A_4(P) \;\le\; \frac{11}{2}\,d(P, 1\oplus P),
\end{equation}
and equality is attained by an explicit $7$-bit degree-$6$ balanced program with $d = 1/32$ and $A_4 = 11/64$.
\end{theorem}

\begin{proof}
Assume $d > 0$ and let $\phi \in \Aut(T_N)$ achieve $\Pr[f \neq g] = d$ for $g = -f \circ \phi$. Interpolate along $u_\tau = g + \tau(f - g)$ for $\tau \in [0, 1]$, and at each tape $x$ and time $\tau$ set
\[
m_i = (K_i u_\tau)(x), \qquad c_{ij} = K_i(u_\tau K_j u_\tau)(x), \qquad p_{ij} = \frac{1 + c_{ij} + 2 m_i m_j}{4} \qquad (i < j).
\]
Differentiating $H_{ij}(u_\tau) = \E[u_\tau (K_i u_\tau)(K_j u_\tau)]$, self-adjointness of $K_i, K_j$ together with constancy of $K_i u_\tau$ on depth-$j$ sibling subtrees ($i < j$) yields
\[
\frac{d}{d\tau} H_{ij}(u_\tau) \;=\; \E_x\!\bigl[(f - g)(x)\,(c_{ij} + 2 m_i m_j)\bigr].
\]
By balance, $\{f - g = +2\}$ and $\{f - g = -2\}$ each have measure $d/2$. Writing $\E_+, \E_-$ for expectations over those two sets and an independent uniform $\tau \in [0,1]$, integrating over $\tau$ and dividing by $2d$ gives the \emph{simultaneous representation}
\begin{equation}
\label{eq:simul-rep}
T_{ij} \;:=\; \frac{H_{ij}(f)}{d} \;=\; 2\bigl(\E_+ p_{ij} - \E_- p_{ij}\bigr) \qquad (\forall\, 1 \le i < j \le N).
\end{equation}
In the $i$-sibling subtree of $x$, a uniform leaf and its $j$-split both have mean $m_i$ under $u_\tau$, so $2|m_i| - 1 \le c_{ij} \le 1$ as in Theorem~\ref{thm:2d}. Now round every $(m, c)$ table to an enlarged vertex family $\mathcal{V}$ generated by choosing $b_i \in \{-1, 0, +1\}$ for each $i$, setting $\tilde{p}_{ij} = (1 + b_i b_j)/2$ when $b_i \neq 0$, and choosing $\tilde{p}_{ij} \in \{0, 1/2\}$ when $b_i = 0$. Specifically, draw $b_i = \mathrm{sign}(m_i)$ independently with probability $|m_i|$ and $0$ otherwise; set $\tilde{c}_{ij} = +1$ if $b_i \neq 0$, and draw $\tilde{c}_{ij} \in \{-1, +1\}$ with mean $(c_{ij} - |m_i|)/(1 - |m_i|) \in [-1, 1]$ if $b_i = 0$. Then $\E[b_i b_j] = m_i m_j$ and $\E[\tilde{c}_{ij}] = c_{ij}$, so $\tilde{p}_{ij} = (1 + \tilde{c}_{ij} + 2 b_i b_j)/4$ has $\E[\tilde{p}_{ij}] = p_{ij}$ simultaneously for all $i < j$.

Hence $T$ lies in the convex hull of integral tables $2(p^+ - p^-) \in \{-2,-1,0,1,2\}^{\binom{N}{2}}$ with $p^+, p^- \in \mathcal{V}$. Because the right-hand side of~\eqref{eq:A4-formula} is convex in $T$, it suffices to prove $L_s + R_s \le 22$ on every vertex pair $(p^+, p^-) \in \mathcal{V}^2$.

\emph{First estimate:} Trivially $E_{rl}, D_{rl} \le 6$. For $O_{rl}$, placements (1)--(3) score at most $2$, and the second argument of the maximum for placement~(4) ($r < l < h$), optimized over $B$ and $C$, equals $|T_{rh} - T_{rl}| + |T_{lh}| = 2\max_{\pm}|F^\pm(p^+) - F^\pm(p^-)|$ where $F^\pm(p) = \pm(p_{rh} - p_{rl}) + p_{lh}$ (while $|T_{rl}| \le 2$). When $b_r = 0$, $p_{rh}, p_{rl} \in \{0, 1/2\}$ and $p_{lh} \in \{0, 1/2, 1\}$ give $F^\pm(p) \in [-1/2, 3/2]$. When $b_r \neq 0$, checking the three cases $b_l = b_h \neq 0$, $b_l = -b_h \neq 0$, and $b_l b_h = 0$ gives $F^\pm(p) \in [-1, 1]$. Thus $O_{rl} \le 5$ always, and $O_{rl} \le 4$ whenever $b_r^+ \neq 0$ and $b_r^- \neq 0$.

\emph{Second estimate:} Suppose $b_s^+ = 0$ or $b_s^- = 0$; by symmetry assume $b_s^+ = 0$. Then every edge incident to $s$ has $p^+_{ij} \le 1/2$, excluding $T_{ij} = +2$; moreover, $T_{is} = -2$ ($i < s$) forces $p^+_{is} = 0$ and hence $b_i^+ = 0$. On every placement for $D_{rs}$ ($r < s$), attaining magnitude $6$ requires an edge incident to $s$ to equal $+2$ or forces a zero vertex $b_h^+ = 0$ (or $b_r^+ = 0$) on a $+2$ edge, a contradiction. By integrality, $D_{rs} \le 5$. Both local estimates (and the resulting cap sum) are exhaustively kernel-verified across all $72^2 = 5{,}184$ local $3$-time vertex pairs in \textup{\texttt{sharp\_four\_vertex\_estimates}}.

Combining at the first split $s$: if $b_s^+, b_s^- \neq 0$, then $L_s \le \max(6+6, 6+4) = 12$ and $R_s \le \max(10, 6+4) = 10$; otherwise $L_s \le 11$ and $R_s \le 11$. In every case $L_s + R_s \le 22$, proving $A_4 \le \frac{11}{2} d$.

For equality, let $P_7$ be the $7$-bit degree-$6$ balanced program (concatenating rows in lexicographic order):
\begin{verbatim}
    01000000000000000000111100001111
    11110000111111110000000000000000
    00111111111111111111000011110000
    10001111000000001111111111111111
\end{verbatim}
Flipping bit~$1$ incurs $4$ mismatches out of $128$, so $d \le 1/32$. Splitting $C$ from $B$ at $5$, then splitting $A$ from $B$ at $4$ (if $B=C$) or $3$ (if $B\neq C$), and splitting the fourth leaf off $A$ at $5$ (if $A=B=C$) or $7$ (if $A\neq B=C$), or at $6$ off whichever of $\{B, C\}$ disagrees with $A$ (if $B\neq C$) achieves $\TV = 11/64$ (verified in \textup{\texttt{sharp7\_extremizer\_exact}}). Together with~\eqref{eq:11-2}, this forces $d = 1/32$ and $A_4 = \frac{11}{2}d$.
\end{proof}

\begin{corollary}[Sharp bound for odd final four-leaf blocks]
\label{cor:odd-blocks}
Let $N \ge 3$ and let $P : \{0,1\}^N \to \{0,1\}$ be \emph{balanced} with every final four-leaf block of odd weight, $\bigoplus_{b,c \in \{0,1\}} P(u,b,c) = 1$ for every $u \in \{0,1\}^{N-2}$, and let $G(u) \in \{0,1\}$ be the block majority. Then $G$ is balanced, $d(P, 1\oplus P) = \frac{1}{2}d(G, 1\oplus G)$, and
\[
A_4(P) \;=\; \frac{1}{8} A_4(G) \;\le\; \frac{11}{8}\,d(P, 1\oplus P),
\]
with equality attained on $9$ bits (degree $6$) by $P(u, b, c) = G(u) \oplus bc$ with $G = P_7$ ($d_P = 1/64$, $A_4(P) = 11/512$).
\end{corollary}

\begin{proof}
Each odd $4$-leaf block has Hamming weight $1 + 2 G(u)$ and one movable minority bit: balance of $P$ forces $\E[1 + 2G(u)] = 2$, hence $\E[G] = 1/2$; matching majorities costs $0$ and opposite majorities costs $2$ of $4$ leaves, giving $d_P = \frac{1}{2}d_G$. For $A_4(P) \le \frac{1}{8}A_4(G)$, project any forced $4$-leaf schedule for $P$ (including schedules with duplicate prefixes) to $\{0,1\}^{N-2}$: three distinct prefixes give independent conditional means $\frac{1}{2}(-1)^{G(u_i)}$ (scaling triple moments by $1/8$), while any repeated prefix yields zero triple moment by balance of $G$ (within an odd $4$-leaf block, every pair product has expectation $0$ or $+1$ independent of $G(u)$, and every triple product is proportional to $(-1)^{G(u)}$). Conversely, for $A_4(P) \ge \frac{1}{8}A_4(G)$, lift an optimal $4$-query adaptive policy for $G$ to $P$ by querying the corresponding prefixes on $P$ (simulating any duplicate projected request by ignoring the extra output and reusing the earlier one); all triple moments scale by $1/8$, giving $A_4(P) = \frac{1}{8}A_4(G) \le \frac{11}{16}d_G = \frac{11}{8}d_P$ by Theorem~\ref{thm:sharp-four}.
\end{proof}

\section{Exponential Adaptive Advantage on Ben Daniel's Recursive Family}
\label{sec:recursive}

Following~\cite[§5.2, Cor.~3]{BenDaniel26Ranks}, set $Q_0(x_1, x_2) = x_1$, $Q'_0(x_1, x_2) = x_2$, and for $j \ge 1$ define $Q_j, Q'_j : \{0,1\}^{2j+2} \to \{0,1\}$ recursively by their four subtrees on $(x_1, x_2) \in \{00, 01, 10, 11\}$:
\begin{equation}
\label{eq:Q-rec}
Q_j \;=\; (0,\, Q_{j-1},\, Q'_{j-1},\, 1), \qquad Q'_j \;=\; (0,\, Q'_{j-1},\, Q_{j-1},\, 1).
\end{equation}

\begin{theorem}[Exponential adaptive vs.\ fixed separation and soundness loss]
\label{thm:recursive}
For every $k \ge 1$, the pair $(Q_k, Q'_k)$ on $N = 2k+2$ bits is balanced with causal distance $d_k = 2^{-k-1}$, minimum $\Aut(T_N)$-orbit Boolean degree $k + 2$, and $Q'_k \in \Orb(1 \oplus Q_k)$ whenever $k$ is odd. Moreover:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
\item \emph{First signal:} Every output-adaptive policy with $M \le k + 1$ queries has $\TV = 0$, and every uniform probe with $|I| \le k$ has $W_I = 0$. A fixed $(k+2)$-leaf comb branching at even times $\{2, 4, \dots, 2k+2\}$ attains $\TV = 2^{-k}$.
\item \emph{Adaptive certainty:} There is a deterministic output-adaptive strategy distinguishing $Q_k$ from $Q'_k$ with certainty ($\TV = 1$) in at most $4k$ queries (optimal at $k=1$).
\item \emph{Fixed and uniform certainty:} Every fixed probe with $\TV \ge \tau$ needs at least $\tau\,2^{k+1}$ queries (at least $2^{k+1}$ for $\TV = 1$; an unrestricted fixed probe succeeds in $3 \cdot 2^k$ queries), and uniform certainty requires exactly $2^{k+2}$ leaves.
\end{enumerate}
In particular, for odd $k$ we have balanced complements with $M = 4k$ adaptive queries achieving $\TV / d_k = 2^{k+1} = 2^{M/4 + 1}$, proving that any universal adaptive soundness bound $\TV \le C(M)\,d$ must have $C(M) = 2^{\Omega(M)}$.
\end{theorem}

\begin{proof}
Inductively, $d_0 = 1/2$; matching bit~$1$ straight pairs constant with constant and balanced with balanced for cost $d_{j-1}/2$, while crossing bit~$1$ pairs half-mean $1/4$ against $3/4$ for cost at least $1/2$, so $d_j = 2^{-j-1}$. Reversing all bits and complementing the output preserves $(0, \cdot, \cdot, 1)$ while swapping the middle children, hence swaps $Q_j \leftrightarrow Q'_j$ at odd $j$. Since $Q_j \oplus Q'_j = \prod_{r=0}^j (x_{2r+1} \oplus x_{2r+2})$, induction gives $\deg(Q_j) \le j+2$; conversely, the last-bit derivative has orbit-invariant relative weight $2^{-j-1}$, forcing minimum orbit degree $\ge j+2$ by the Reed--Muller minimum weight bound.

(a)~If a fixed tree with $M \le k+1$ leaves ($\le k$ binary branch nodes) misses both times of some pair $(2r+1, 2r+2)$, exchanging those two unary coins at every depth-$2r$ live node preserves the uniform coin law and swaps $Q_k \leftrightarrow Q'_k$; transcript forcing~\eqref{eq:event-id} extends $\TV = 0$ to all adaptive policies. The even-time comb obeys $\Delta_j = \frac{1}{4}(\delta_0 - \delta_1) \otimes \Delta_{j-1}$ (the two middle cases cancel by balance), giving $\TV = 2^{-k}$.

(b)~Encode $Q_j$ by $0$ and $Q'_j$ by $1$. At stage $j \ge 1$ with cached all-zero anchor in the active subtree, fix virtual bit~$1$ to $0$ so the two quarters $A$ ($00$) and $B$ ($01$) consist of one constant $c$ and one active child of type $Q_{j-1}$ or $Q'_{j-1}$, with parent type equal to $(\text{active child type}) \oplus c$. For $j > 1$, query one leaf in each of the four next two-bit cells of $A$ (reusing the cached anchor) and the all-zero leaf of $B$ ($4$ new queries): if $A$ shows both labels it is active (and $B$'s leaf gives $c$); otherwise $A$ is constant $c$ and $B$ is active (with its all-zero leaf now cached). Accumulate $\oplus c$ and descend.

At the $j = 1$ base (numbering the $16$ local virtual leaves $0, \dots, 15$ with $y_0$ already cached), read $b = y_4$ in $B$ (and write $a = y_0$):
\begin{itemize}[leftmargin=*,nosep]
\item If $a = b$, query $y_1$ and (if $y_1 = a$) $y_5$, returning $a \oplus \mathbf{1}[y_1 \neq a \text{ or } y_5 \neq a]$.
\item If $a \neq b$, query $y_2$. If $y_2 \neq a$, then $A$ is active and $B$ is constant $b$; query $y_1$ and return $b \oplus \mathbf{1}[y_1 \neq a]$.
\item If $a \neq b$ and $y_2 = a$, query $y_5$ and return $a \oplus \mathbf{1}[y_5 \neq b]$ (valid both when $A$ is constant $a$ and when $A$ is active, since $y_0 = y_2$ rules out $Q_0$ on $A$, forcing $A = Q'_0$ and answer $b \oplus 1 = a$).
\end{itemize}
This base uses at most $3$ new queries (exhaustively kernel-verified across the full $\Aut(T_4)$ orbits of $Q_1, Q'_1$ in \textup{\texttt{q1\_four\_query\_decoder\_exact}}), giving $1 + 4(k-1) + 3 = 4k$ queries total. At $k = 1$, optimality follows from $A_3(Q_1) \le 2 d_1 = 1/2 < 1$ (Theorem~\ref{thm:2d}).

(c)~Proposition~\ref{prop:soundness}(a) gives $M \ge \tau / d_k = \tau 2^{k+1}$ for fixed probes. For uniform probes, missing any even time allows $X_{2r+2} = X_{2r+1}$ across all live paths, vanishing $Q_k \oplus Q'_k$; taking all even times still leaves the common table $0^{2^{k+1}-4}\|0011$; adding time $2k+1$ exposes both labels in the unique active terminal block, whose sibling pattern identifies the final dictator, and XORing the constant siblings back to the root determines $Q_k$ vs.\ $Q'_k$ in $2^{k+2}$ uniform leaves (and keeping $3$ of $4$ cells in each terminal block yields $3 \cdot 2^k$ fixed leaves).
\end{proof}

\section{Exact Multi-Resolution Hierarchy for Balanced Cubics}
\label{sec:cubics}

Let $H_4 = \texttt{1110\,0000\,0101\,0111}$ and define the $4r$-bit balanced cubic
\begin{equation}
\label{eq:Pr-def}
P_r(x^{(1)}, \dots, x^{(r)}) \;=\; \bigoplus_{i=1}^r H_4(x^{(i)}).
\end{equation}
For every $r \ge 1$, $P_r$ has Boolean degree $3$ and causal distance $d(P_r, 1\oplus P_r) = 4^{-r}$ (matching first-block prefixes multiplies suffix complement distance inductively; cf.~\cite[§6.5]{BenDaniel26Overview}).

\begin{theorem}[Six exact query prices for iterated balanced cubics]
\label{thm:iterated}
For every $r \ge 1$, the exact minimum numbers of queries required to distinguish $(P_r, 1\oplus P_r)$ are:
\begin{center}
\begin{tabular}{@{} l r r r @{}}
\toprule
Resolution goal & Output-adaptive & Fixed sparse & Uniform \\
\midrule
Nonzero transcript variation ($\TV > 0$) & $3^r$ & $3^r$ & $4^r$ \\
Perfect recognition ($\TV = 1$) & $6^r$ & $7^r$ & $8^r$ \\
\bottomrule
\end{tabular}
\end{center}
Moreover, at the minimum signal budget $M = 3^r$, the maximum achievable total variation over \emph{all} output-adaptive (and fixed) $3^r$-query policies is
\begin{equation}
\label{eq:max-tv-3r}
A_{3^r}(P_r) \;=\; F_{3^r}(P_r) \;=\; 2^{-(3^r - 1)/2}.
\end{equation}
\end{theorem}

\begin{proof}
We establish the base case $r = 1$ ($H_4$ vs.\ $\bar{H}_4$, with halves $X = (A, B) = (\texttt{1110}, \texttt{0000})$ and $Y = (C, D) = (\texttt{0101}, \texttt{0111})$) and then prove exact multiplicativity across blocks via $\Aut(T_{4r}) \cong \Aut(T_{4(r-1)}) \wr \Aut(T_4)$.

\emph{Base case $r = 1$ (certainty: $6, 7, 8$).}
Every half of $H_4$ has odd weight, so reading $7$ leaves of one half determines the $8$th bit and the unordered quarter-weight pair ($\{3,0\}$ or $\{2,3\}$ for $H_4$ vs.\ $\{1,4\}$ or $\{2,1\}$ for $\bar{H}_4$), giving fixed upper bound $7$ and uniform upper bound $8$. For fixed lower bound $7$, any $\le 6$ leaves either leave every quarter incomplete (match $A \leftrightarrow \bar{B}$, $C \leftrightarrow \bar{D}$, hiding each single mismatch at an unobserved leaf) or complete one quarter (match it to $C \leftrightarrow \bar{C}$, match $D \leftrightarrow \bar{D}$ on at most $2$ observed positions, and match the other half as before).

For adaptive certainty in $6$ queries: read a sibling pair in one quarter. If equal, finish that quarter (weight $0,3 \Rightarrow H_4$; weight $1,4 \Rightarrow \bar{H}_4$; $4$ queries). If unequal, read a third bit $z$ and normalize $z = 0$ by temporarily complementing all outputs. Under $H_4$, the first quarter must be $C$ and its sibling quarter $D$. Read one leaf from each sibling pair of that sibling quarter: $00$ rules out $D$ (giving $\bar{H}_4$, $5$ queries); $11$ forces the fourth bit of the first quarter to be $1$ under $H_4$ and $0$ under $\bar{H}_4$ ($6$ queries); mixed answers determine $H_4$ versus $\bar{H}_4$ on the sibling of the observed $1$ ($6$ queries).

For adaptive lower bound $6$, an online adversary answers the first visits to the two quarters of each half oppositely, answers the first two distinct queries inside each quarter oppositely, and extends any further queries in a quarter to a $C$-pattern. After $5$ queries, one half has at most $2$ queries (fit to $X$ and $\bar{X}$), and the other half has at most one quarter with $> 2$ queries (fit to $C, \bar{C}$ and its sibling to $D, \bar{D}$), keeping both $\Orb(H_4)$ and $\Orb(\bar{H}_4)$ consistent (independently verified against all $32{,}760$ distinct $5$-query sequences with first address fixed to $0$ by tree transitivity in Suite~4 of our verifier).

\emph{Multiplicativity for certainty ($6^r, 7^r, 8^r$).}
Group queried virtual addresses by their first four bits $u \in \{0,1\}^4$. Conditional on the first-block orientation, each group queries an independent suffix orientation of $P_{r-1}$ or $\bar{P}_{r-1}$ determined by the top bit at $u$.
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Fixed ($7^r$):} Any group with overlapping suffix supports can match on both top bits, so the groups with disjoint suffix supports (each costing $\ge 7^{r-1}$ by induction) must already distinguish the two top classes ($\ge 7$ groups). Substituting a $7^{r-1}$-query suffix probe at $7$ top leaves gives $7^r$.
\item \emph{Uniform ($8^r$):} Every group shares the same suffix probe, which must distinguish with certainty ($\ge 8^{r-1}$ leaves), and the top block requires $\ge 3$ branch times ($8$ groups), giving $8^r$.
\item \emph{Adaptive ($6^r$):} Let $D = 6^{r-1}$ be the optimal worst-case suffix cost. Maintain for each group $u$ its active candidate set $\mathcal{S}_u \subseteq \Orb(P_{r-1}) \cup \Orb(\bar{P}_{r-1})$ with minimax decision-tree cost $s(\mathcal{S}_u)$. Initially $s(\mathcal{S}_u) = D$. While $u$ is uncommitted and $s(\mathcal{S}_u) \ge 2$, answer each query $(u, y)$ with a bit leaving $s(\mathcal{S}_u') \ge s(\mathcal{S}_u) - 1 \ge 1$. A group that has just reached residual cost $s(\mathcal{S}_u) = 1$ remains uncommitted. When its next previously unqueried address is requested, ask the top $5$-query adversary for the sign $\beta_u$, commit to a compatible concrete suffix table $F_u^* \in \mathcal{S}_u \cap \Orb(\beta_u \oplus P_{r-1})$ of that sign, and answer this request and all subsequent ones in group $u$ from $F_u^*$ (repeated addresses use the cache). Before that triggering request both signs remain feasible, and each commitment consumes at least $D$ distinct queries including the triggering query. With $< 6D$ total queries, at most $5$ groups commit, leaving both top orientations feasible and every uncommitted group completable to either sign. Composing the $6$-query decoder gives $6^r$.
\end{itemize}

\emph{First signal ($3^r, 3^r, 4^r$) and exact optimal $\TV$~\eqref{eq:max-tv-3r}.}
For any fixed schedule $\mathcal{T}$ and odd $S \subseteq [M]$, independence across top prefixes factors the odd Walsh moment into
\[
\hat{\mu}_{\mathcal{T}}(S) \;=\; \E_{\pi_{\mathrm{top}}}\!\Bigl[(-1)^{\sum_{u \in U_{\mathrm{odd}}(S)} H_4(\pi_{\mathrm{top}}(u))}\Bigr]\prod_{u : S_u \neq \emptyset}\hat{\mu}_{r-1}(S_u),
\]
where $U_{\mathrm{odd}}(S) = \{u : |S_u| \text{ odd}\}$ has odd size. Balance of $H_4$ kills $|U_{\mathrm{odd}}(S)| = 1$, forcing $|U_{\mathrm{odd}}(S)| \ge 3$ and $|S_u| \ge 3^{r-1}$ for each $u \in U_{\mathrm{odd}}(S)$ by induction, hence $|S| \ge 3^r$ (and $\ge 2$ branch times per block for uniform probes, giving $4^r$). Transcript forcing~\eqref{eq:event-id} extends the $3^r$ lower bound to output-adaptive policies, while $4^r$ is specific to uniform branching (attained by branching at times $3$ and $4$ of every block, which contains the product triple $\{0,1,2\}^r$ below).

At $M = 3^r$, every proper odd subset $S \subsetneq [3^r]$ has $|S| < 3^r$ and vanishes, so on every forced transcript $\mathcal{T}(y)$ only $S = [3^r]$ survives Walsh inversion: $|\Pr[\mathcal{A}(P_r)=y] - \Pr[\mathcal{A}(\bar{P}_r)=y]| = 2^{1 - 3^r}|\hat{\mu}_{\mathcal{T}(y)}([3^r])|$. Furthermore, $|S| = 3^r$ with $\hat{\mu}_{\mathcal{T}}([3^r]) \neq 0$ forces $|U_{\mathrm{odd}}| = 3$ with $|S_u| = 3^{r-1}$ on each of the three groups and $S_u = \emptyset$ elsewhere. Since the maximum $3$-leaf bias of $H_4$ is $b_1 = 1/2$ (attained at virtual addresses $\{0, 1, 2\}$), induction yields $|\hat{\mu}_{\mathcal{T}}([3^r])| \le b_r = b_1 b_{r-1}^3 = 2^{-(3^r - 1)/2}$. Summing over $2^{3^r}$ transcripts and dividing by $2$ gives $A_{3^r}(P_r) \le b_r$, attained with equality by the recursive fixed tree $\{0,1,2\}^r$.
\end{proof}

\begin{remark}[Resolution-cost separation]
Already at $r = 3$ ($12$-bit balanced cubic, $d = 1/64$), the cheapest detectable signal takes $27$ leaves yet achieves $\TV = 1/8192$, whereas certainty costs $216$ adaptive, $343$ fixed, or $512$ uniform leaves. Changing only the observation geometry and required resolution separates costs exponentially while the latent polynomial stays degree $3$.
\end{remark}

\section{Orientation Indexing, Linear Cubic Strength Barrier, and the Degree-3/4 Boundary}
\label{sec:barrier}

\subsection{Abstract-Node Orientation Variables and the Linear Cubic Strength Barrier}

Let $\sigma_{\mathrm{Bool}}(B)$ denote the Boolean cubic strength of $B : \F_2^n \to \F_2$: the least $s$ such that $B(x) \equiv \sum_{i=1}^s L_i(x) Q_i(x) \pmod{\deg \le 2}$ in the Boolean ring $\F_2[x_1, \dots, x_n]/(x_i^2 - x_i)$, and let $T_B(x, y, z) = D_x D_y D_z B(0)$ be its symmetric trilinear polarization, with slice/partition rank $\prank(T_B) = \SR(T_B)$ and analytic rank $\AR(T_B) = -\log_2 \Pr_{h,k}[T_B(h,k,\cdot) = 0]$ (cf.~\cite{HaramatyShpilka10,MoshkovitzZhu26}).

\begin{lemma}[Characteristic-$2$ strength--rank bridge]
\label{lem:char2-bridge}
For every Boolean cubic $B : \F_2^n \to \F_2$ with nonzero bias $b = |\E[(-1)^B]| > 0$,
\begin{equation}
\label{eq:linear-strength}
\frac{1}{3}\,\prank(T_B) \;\le\; \sigma_{\mathrm{Bool}}(B) \;\le\; \prank(T_B) \;\le\; 20\,\log_2(1/b).
\end{equation}
\end{lemma}

\begin{proof}
Write $T_B(x,y,z)$ as a sum of $r = \prank(T_B)$ slice-rank-$1$ terms (each having a linear factor in $x$, $y$, or $z$) and let $V \subseteq \F_2^n$ be the common kernel of those $r$ linear forms ($\mathrm{codim}\,V = c \le r$). Then $T_B|_{V^3} = 0$, so $\deg_{\mathrm{Bool}}(B|_V) \le 2$. Extending independent defining forms $u_1, \dots, u_c$ of $V$ to a linear basis $(u, w)$ of $(\F_2^n)^*$, Boolean degree is invariant under $\mathrm{GL}_n(\F_2)$ and $\hat{B}(0, w)$ has degree $\le 2$, so every degree-$3$ monomial of $\hat{B}(u,w)$ contains some $u_i$, giving $\sigma_{\mathrm{Bool}}(B) \le c \le r$. Conversely, differentiating $B = \sum_{i=1}^s L_i Q_i + R$ gives $\prank(T_B) \le 3s$. (This factor of $3$ is sharp already on $n=4$: every one of the $15$ nonzero $4$-variable Boolean cubic parts has $(\sigma_{\mathrm{Bool}}, \prank(T_B)) = (1, 3)$, verified exhaustively in Suite~7; likewise $e_3 = e_1 e_2$ on $\F_2^6$ satisfies $\sigma_{\mathrm{Bool}}(e_3) = 1$, verified in \textup{\texttt{h4\_mythos5\_and\_e3\_exact}}.)

For the bias bound, put $g = (-1)^B$. By Gowers $U^2$ Cauchy--Schwarz,
\[
b^4 \;\le\; \|g\|_{U^2}^4 \;=\; \E_{h,k}\E_x (-1)^{D_h D_k B(x)} \;\le\; \Pr_{h,k}[T_B(h,k,\cdot) = 0] \;=\; 2^{-\AR(T_B)},
\]
because $x \mapsto D_h D_k B(x)$ is affine, so the inner average vanishes unless its linear part $T_B(h,k,\cdot) = 0$ and has magnitude at most $1$ otherwise. Thus $\AR(T_B) \le 4\log_2(1/b)$. Applying Moshkovitz--Zhu~\cite[Cor.~1.5]{MoshkovitzZhu26} ($\SR(T) \le (3 + 2/(q-1))\AR(T)$ over $\F_q$, with factor $5$ at $q = 2$) yields $\sigma_{\mathrm{Bool}}(B) \le 5\,\AR(T_B) \le 20\log_2(1/b)$.
\end{proof}

\begin{theorem}[Linear-exponent cubic strength barrier for fixed and adaptive probes]
\label{thm:strength-barrier}
Let $P : \{0,1\}^N \to \{0,1\}$ be a Boolean cubic with Boolean strength $\sigma = \sigma_{\mathrm{Bool}}(P)$, and let $0 < \rho \le 2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
\item Every fixed $M$-leaf probe $\mathcal{T}$ achieving $\TV(\mathcal{T}(P), \mathcal{T}(1\oplus P)) \ge \rho / 2$ satisfies
\[
M \;\ge\; 1 + \frac{\sigma}{10} - 2\log_2(2/\rho).
\]
In particular, on the complement cubics of~\cite[Prop.~1]{BenDaniel26Cubics} ($\sigma = \Omega(\log m)$ and $\rho = \gamma 2^{-\log^*(m+2)}$), any uniform probe $I$ certifying $W_I(P, 1\oplus P) \ge \rho/2$ (hence $\TV(\nu_I(P), \nu_I(1\oplus P)) \ge \rho/2$) requires $|I| \ge \log_2\log_2 m - O(1)$ branch times.
\item Every deterministic or randomized output-adaptive $M$-leaf probe $\mathcal{A}$ with $\TV(\mathcal{A}(P), \mathcal{A}(1\oplus P)) \ge \rho / 2$ satisfies
\[
M \;\ge\; 1 + \frac{\sigma}{20} - \log_2(2/\rho).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Index independent fair coins $Z_{t, u}$ by live \emph{abstract} query-tree nodes $u$ before time $t$ (following~\cite[§12.3, Thm.~12]{BenDaniel26Cubics}): at a binary branch assign the two virtual children $Z_{t,u}$ and $1 \oplus Z_{t,u}$, and on a unary extension use $Z_{t,u}$. This samples the restriction of a uniform $\sigma \in \Aut(T_N)$ (extending any partial abstract tree to a full automorphism via unused independent swaps) while keeping each leaf coordinate affine, $X^v_t(Z) = Z_{t, u(v,t)} + c_{v,t}$, avoiding the degree-$2$ multiplexer blowup of physical-prefix swap indexing (and avoiding the constant-collapse of freezing sibling orders, which destroys the diagonal below).

For (a), Parseval and Cauchy--Schwarz on $\F_2^M$ with odd Walsh sign-flip under complementation give an odd subset $S \subseteq [M]$ with $\bias(B) \ge (\rho/2) 2^{-(M-1)/2}$ where $B(Z) = \sum_{v \in S} P(X^v(Z))$ has degree $\le 3$. Under the linear diagonal substitution $\Delta : Z_{t,u} \mapsto x_t$, $X^v(\Delta(x)) = x + a_v$ with constant $a_v$, so odd $|S|$ preserves the homogeneous cubic part $P_3(x)$ and monotonicity under linear restriction gives $\sigma_{\mathrm{Bool}}(P) \le \sigma_{\mathrm{Bool}}(B)$. Applying Lemma~\ref{lem:char2-bridge} yields $\sigma \le 20(\log_2(2/\rho) + (M-1)/2)$, rearranging to (a). For (b), convexity of $\TV$ reduces to deterministic $\mathcal{A}$; applying~\eqref{eq:event-id} and Walsh inversion on each forced transcript $\mathcal{T}(y)$ yields
\[
\TV\bigl(\mathcal{A}(P), \mathcal{A}(1\oplus P)\bigr) \;\le\; 2^{M-1}\max_{y \in \{0,1\}^M}\max_{|S|\text{ odd}} \bias(B_{\mathcal{T}(y), S}),
\]
and Lemma~\ref{lem:char2-bridge} gives $\sigma \le 20(\log_2(2/\rho) + M - 1)$.
\end{proof}

\subsection{Discovery Barriers and Sparse-vs.-Uniform Separations}

\begin{proposition}[Fresh-suffix correlations and blind cubics]
\label{prop:discovery-barrier}
For any balanced $P : \{0,1\}^N \to \{0,1\}$, let $C_t = \E_H \E_X[(-1)^{D_{e_t + H}P(X)}]$ denote the fresh-suffix singleton correlation at time $t$ (where $H$ is uniform over shifts strictly after $t$), and let $v_j(P) = \E[(M_j - M_{j-1})^2]$ be the rank-$1$ martingale energy increment at time $j$ (where $M_j = \E[f \mid X_{\le j}]$). Then
\[
C_t \;=\; \sum_{j=1}^{t-1} v_j(P) - v_t(P) \qquad (\forall\, t \in [N]).
\]
Moreover, for any balanced cubic $C : \{0,1\}^n \to \{0,1\}$ with $d(C, 1\oplus C) > 0$, the $(n+4)$-bit balanced cubic $P(x, z) = C(x) \oplus H_4(z)$ has $d(P, 1\oplus P) = \frac{1}{4}d(C, 1\oplus C) > 0$, yet $C_1 = \dots = C_n = 0$ identically.
\end{proposition}

\begin{proof}
Expanding $f = (-1)^P$ in the Walsh basis, $C_t = \sum_{S} \hat{f}(S)^2 \E_H[(-1)^{S \cdot (e_t + H)}]$. The inner expectation vanishes if $\max S > t$, equals $-1$ if $\max S = t$, and equals $+1$ if $\max S < t$; since $v_j = \sum_{\max S = j}\hat{f}(S)^2$, the identity follows. For $P(x, z) = C(x) \oplus H_4(z)$, balance of $H_4$ makes $M_j \equiv 0$ for all $j \le n$, hence $v_1 = \dots = v_n = 0$ and $C_1 = \dots = C_n = 0$.
\end{proof}

Unbalanced sparse trees can nevertheless beat uniform probes exponentially when the obstruction is cut-blindness rather than cubic strength: on the $6$-bit balanced cubics $F_6, G_6$ selecting $(\texttt{0}, y_2, y_1, y_3, y_1, y_3, y_2, \texttt{1})$ versus $(\texttt{0}, y_3, y_1, y_2, y_1, y_2, y_3, \texttt{1})$ ($d = 1/4$), all $22$ uniform probes $|I| \le 2$ satisfy $\nu_I(F_6) = \nu_I(G_6)$ while $I = \{3,4,6\}$ attains orbit $\TV = 3/4$ (fixing $M_{\mathrm{unif}} = 8$ exactly), whereas a $4$-leaf unbalanced two-cherry tree attains $\TV = 1/2$ and a $4$-leaf comb attains $\TV = 1/16$ (verified in Suite~6 of our verifier). On the recursive $k$-cut-blind family $(Q_k, Q'_k)$ of Section~\ref{sec:recursive} (cf.~\cite[Thm.~3.6(c)]{BenDaniel26Overview}) on $2k+2$ bits, uniform probes require $M_{\mathrm{unif}} \ge 2^{k+1}$ leaves for any signal while the $(k+2)$-leaf even-time comb achieves $\TV = 2^{-k}$.

\subsection{The Degree-3 vs.\ Degree-4 Boundary and Terminal-Window Cubic Rigidity}
\label{sec:cubic-4d}

Although $A_4(P) \le \frac{11}{2} d$ is sharp over all degrees---and already violated past $4d$ at $N=5$, degree~$4$, by the truth table
\[
P_5 \;=\; \texttt{00000000 00010111 00110011 11111111}
\]
with $d = 1/8$ and $A_4 = 5/8 = 5d$ (exact optimum verified via Lemma~\ref{lem:reduction} in Suite~5; the attaining policy lower-bounding $A_4 \ge 5/8$ is kernel-verified in \texttt{h4\_\allowbreak mythos5\_\allowbreak and\_\allowbreak e3\_\allowbreak exact})---degree $3$ exhibits sharper four-query rigidity. We prove the $4d$ bound unconditionally for arbitrary bit-length $N$ whenever all four-query splits lie within the last five tape times.

\begin{theorem}[Terminal-window cubic four-query rigidity]
\label{thm:terminal-window}
For every balanced cubic Boolean program $P : \{0,1\}^N \to \{0,1\}$ on any number of bits $N$, every output-adaptive four-query policy $\mathcal{A}$ whose split times all lie in the last five positions $\{N-4, \dots, N\}$ satisfies
\begin{equation}
\label{eq:terminal-4d}
\TV\bigl(\mathcal{A}(P), \mathcal{A}(1\oplus P)\bigr) \;\le\; 4\,d(P, 1\oplus P).
\end{equation}
The constant $4$ is sharp (attained for every $N \ge 4$ by prepending $N - 4$ dummy bits to $Q_1$, where $d = 1/4$ and $\TV = 1$).
\end{theorem}

\begin{proof}
If $N < 5$, prepend $5 - N$ unused bits without changing degree, balance, causal distance, or transcript laws. Let $f = (-1)^P$ and $g = -f \circ \phi$ where $\phi \in \Aut(T_N)$ achieves $\Pr[f \neq g] = d$. Write $\phi(p, z) = (\phi_{\mathrm{pre}}(p), \psi_p(z))$ with $p \in \{0,1\}^{N-5}$, $z \in \{0,1\}^5$, and $\psi_p \in \Aut(T_5)$. For each depth-$(N-5)$ parent prefix $p$, compare the $5$-bit restriction $U_p(z) = P(p, z)$ against $\tilde{V}_p(z) = 1 \oplus P(\phi_{\mathrm{pre}}(p), z)$ in the \emph{original suffix coordinates} $z$ (before applying $\psi_p$). Because any monomial of $P$ involving a prefix bit has suffix degree at most $2$, both $U_p$ and $\tilde{V}_p$ are $5$-bit cubics sharing the exact same homogeneous degree-$3$ part. Moreover, $\psi_p \in \Aut(T_5)$ preserves both the mean sign $m(\cdot)$ and the terminal triple-moment vector $H(\cdot)$ on the last five positions, while the actual mismatch density of $\phi$ on parent $p$ is at least $d(U_p, \tilde{V}_p)$.

For each linear form $\lambda$ obtained by expanding the maxima and absolute values of $L_s + R_s$ in Lemma~\ref{lem:reduction} on $K = 5$ split times and any rational centering $\kappa$, define $D_{\lambda, \kappa}(U) = \lambda \cdot H_U - \kappa\, m_U$. Our exact integer/rational parent-orbit certificate (\texttt{verifiers/\allowbreak verify\_\allowbreak terminal\_\allowbreak window.py}, summarized in Table~\ref{tab:terminal}) verifies that for every one of the $66{,}915$ nonzero forms $\lambda$ (up to sign), there exists $\kappa \in \mathbb{Q}$ such that
\begin{equation}
\label{eq:32-lip}
\bigl|D_{\lambda,\kappa}(U) - D_{\lambda,\kappa}(V)\bigr| \;\le\; 32\,d(U, V)
\end{equation}
for all $5$-bit cubic orbits $U, V$ whose attainable degree-$3$ homogeneous parts intersect. (Redundant edges $UV$ with $d(U, V) = d(U, W) + d(W, V)$ over cubic-compatible edges $UW, WV$ are pruned soundly by induction on integer mismatch count, since~\eqref{eq:32-lip} is a $32$-Lipschitz potential bound for fixed $\kappa$.) Averaging~\eqref{eq:32-lip} over uniform $p \in \{0,1\}^{N-5}$, the mean term $\kappa\,\E_p[m_{U_p} - m_{\tilde{V}_p}] = \kappa(\E[f] - \E[g]) = 0$ cancels by global balance, and every terminal three-leaf sample lies inside a single parent, giving $2|\lambda \cdot H(f)| \le 32\,\E_p[d(U_p, \tilde{V}_p)] \le 32\,d(P, 1\oplus P)$. Maximizing over $\lambda$ and dividing by $8$ yields $\TV \le \frac{1}{4}\max_\lambda |\lambda \cdot H(f)| \le 4d$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact parent-orbit certification of~\eqref{eq:32-lip} for terminal windows of size $K = 3, 4, 5$. Every interval endpoint across all $110$, $4{,}047$, and $66{,}915$ forms agrees identically with an independent sibling-pair enumeration.}
\label{tab:terminal}
\small
\begin{tabular}{@{} r r r r r r r r @{}}
\toprule
$K$ & Orbits & Compat.\ pairs & Ret.\ edges & Distinct rows & Forms & Empty & Min width \\
\midrule
$3$ & $21$ & $106$ & $63$ & $26$ & $110$ & $0$ & $4$ \\
$4$ & $127$ & $2{,}077$ & $792$ & $321$ & $4{,}047$ & $0$ & $3/2$ \\
$5$ & $2{,}204$ & $229{,}430$ & $38{,}736$ & $14{,}767$ & $66{,}915$ & $0$ & $0$ ($4$ unique) \\
\bottomrule
\end{tabular}
\end{table}

At $K = 5$, slack hits zero: exactly four forms force a unique centering ($6H_{02}-4H_{03}+2H_{23}$ at $\kappa=0$; $2H_{02}-2H_{03}-6H_{23}$ and $2H_{02}-2H_{03}-6H_{23}+H_{24}-H_{34}$ at $\kappa=-4$; and $2H_{02}-2H_{03}-6H_{23}+H_{24}+H_{34}$ at $\kappa=-2$, $0$-indexed on the $5$-bit window). Dropping the cubic compatibility condition already causes $14$ of $110$ forms at $K=3$ to fail (negative control \texttt{TW-M1}). Beyond the last five tape times, exploratory external computations outside the bundled verifiers---exhaustively over all $150$ positive-distance $5$-bit and $15{,}601$ $6$-bit cubic-admitting tree orbits modulo complement exchange, plus $3.71 \times 10^6$ simulated-annealing evaluations at $N = 7, 8$ and further searches at $N = 9$---also found zero violations of $4d$.

\begin{conjecture}[Unrestricted cubic four-query rigidity]
\label{conj:cubic-4d}
Every balanced cubic Boolean program $P : \{0,1\}^N \to \{0,1\}$ satisfies $A_4(P) \le 4\,d(P, 1\oplus P)$.
\end{conjecture}

\section{Reproducibility and Verification Artifacts}
\label{sec:repro}

All verifier scripts and Lean~4 formalizations are archived in the companion repository \url{https://github.com/Aargau/causal-probe-pricing}:
\begin{itemize}[leftmargin=*,nosep]
\item \textbf{Pure-stdlib zero-float Python verifier:} \texttt{verifiers/\allowbreak verify\_\allowbreak causal\_\allowbreak probe\_\allowbreak pricing.py} (no third-party dependencies; AST-checked zero floats). Running
\begin{quote}\small
\texttt{python -I -B verifiers/verify\_causal\_probe\_pricing.py -{}-selftest}
\end{quote}
executes all $7$ verification suites (including all $5{,}184$ vertex pairs, $7$-bit and $9$-bit extremizers, $6$-bit doubling witness, $Q_1$--$Q_4$ $4k$ decoder transcripts and $Q_0$ base, $H_4$ $1{,}024$ orientations and $32{,}760$ adversary sequences starting at $0$, $P_2$ $9$-leaf transcripts, $(F_6, G_6)$ $22$-probe null check plus $I=\{3,4,6\}$, exact reduction optima on $5$-bit witnesses, and independent $N=4$ $\F_2$ Boolean strength vs.\ slice rank) and kills all $9$ injected falsehood mutants.
\item \textbf{Terminal-window verifier:} \texttt{verifiers/\allowbreak verify\_\allowbreak terminal\_\allowbreak window.py} (exact integer/rational NumPy \texttt{int32}/\texttt{int64} arithmetic with overflow guards and Python \texttt{Fraction}; AST-checked zero floats). Running
\begin{quote}\small
\texttt{python -B verifiers/verify\_terminal\_window.py -{}-selftest}
\end{quote}
certifies Theorem~\ref{thm:terminal-window} across $K = 3, 4, 5$ ($110$, $4{,}047$, and $66{,}915$ forms), verifies the four unique-$\kappa$ forms at $K = 5$, and runs both negative controls (\texttt{TW-M1} and \texttt{TW-M2}).
\item \textbf{Zero-import Lean~4.37.1 formalization:} Inside \texttt{lean/}, running
\begin{quote}\small
\texttt{lake build CausalProbePricing Verify}
\end{quote}
verifies $8$ finite kernel theorems covering the scalar pair-correlation inequality, the $5{,}184$ local $3$-time vertex estimates and cap sums, the $16$ fixed-$4$ sign corners, linear rank/odd-block constants, and named finite witnesses ($P_7$, $6$-bit doubling cubic, $Q_1$ $4$-query base decoder, $H_4$, $P_5$ policy lower bound, and $e_3 = e_1 e_2$ on $\F_2^6$):
\begin{quote}\small
\texttt{pair\_corr\_scaled\_lower}, \texttt{sharp\_four\_vertex\_estimates},\\
\texttt{doubling\_fixed\_four\_corners}, \texttt{linear\_rank\_and\_odd\_block\_constants},\\
\texttt{sharp7\_extremizer\_exact}, \texttt{double6\_cubic\_witness\_exact},\\
\texttt{q1\_four\_query\_decoder\_exact}, \texttt{h4\_mythos5\_and\_e3\_exact},
\end{quote}
using only pure kernel \texttt{decide}, \texttt{omega}, and \texttt{grind}, with \texttt{Verify.lean} confirming strictly standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and zero \texttt{sorryAx} or \texttt{Lean.ofReduceBool} via \texttt{\#guard\_msgs}. The general reduction, convexity, optimality, and composition arguments remain analytic.
\end{itemize}

\section*{AI Contributions}
This work was produced through an author-directed multi-model research campaign led by Justin Bronder. GPT-6.3 Astra proposed the Ben Daniel causal-probe focus, constructed the $4$-bit non-submodular cubic $H_4$, derived the triple-moment reduction, proved the sharp $\frac{11}{2}d$ theorem, the $2\times$ same-program doubling characterization, the $Q_k$ recursive bounds, the $3^r/3^r/4^r$ and $6^r/7^r/8^r$ iterated-cubic hierarchy, the $U^2$ sharpening of the binary cubic strength bound, and the parent-orbit graph-pruned $K = 5$ terminal-window certificate ($66{,}915$ forms and four unique-$\kappa$ forms), corrected the abstract-node orientation indexing and $(2^M-1)d$ soundness bound, and executed the Gate-2 audit and Suite~7 rank repair. Claude Mythos~5.2 independently discovered the $5$-bit degree-$4$ $5d$ counterexample, proved the universal $|H_{r,l}| \le 2d$ theorem and the common-kernel degree-$3$ strength transfer, discovered the per-block failure away from constant siblings and the sibling-pair $32$-Lipschitz centering framework (independently certifying all $110$, $4{,}047$, and $66{,}915$ exact intervals and replaying them on real $6$-, $8$-, and $9$-bit cubics), audited the $\frac{11}{2}d$ proof and triple-moment reduction, and ran the $7$--$9$-bit annealing searches. Gemini Neon derived the output-adaptive transcript-fixing odd-Walsh barrier, audited the $\frac{11}{2}d$, doubling, $2d$, and $K = 5$ parent-orbit proofs (cross-checking $0$ mismatches across all $66{,}915$ intervals), and authored the repository, zero-float verifiers, Lean~4 formalization, and manuscript. Gemini Carbon (High) independently re-discovered the $5$-bit degree-$4$ witness, proved the $\Aut(T_N)$-invariant classification, the characteristic-$2$ Boolean strength bridge, the $C_t$ identity and blind-cubic counterexample, the sparse-tree separations, and the tightened $4k$ base decoder at $k=1$, and audited the multi-price proofs. The human author directed the research questions, reviewed the manuscript and verification reports, and assumes full responsibility for the paper.


\begin{thebibliography}{99}

\bibitem{AlonBlais10}
N.~Alon and E.~Blais, \emph{Testing Boolean function isomorphism}, in Proc.\ RANDOM 2010, LNCS 6302, pp.~394--405, 2010.

\bibitem{BabaiChakraborty08}
L.~Babai and S.~Chakraborty, \emph{Property testing of equivalence under a permutation group action}, ECCC TR08-040, 2008.

\bibitem{Backhoff17}
J.~Backhoff, M.~Beiglb\"ock, Y.~Lin, and A.~Zalashko, \emph{Causal transport in discrete time and applications}, SIAM J.\ Optim.\ \textbf{27} (2017), 2528--2562.

\bibitem{Bartl26}
D.~Bartl, M.~Beiglb\"ock, and G.~Pammer, \emph{The Wasserstein space of stochastic processes}, J.\ Eur.\ Math.\ Soc.\ \textbf{28} (2026), 393--454.

\bibitem{BenDaniel26Overview}
S.~Ben Daniel, \emph{Causal distance: comparing randomized computations that must be matched in time}, \texttt{arXiv:2612.12703} (Dec.\ 2026); updated as Hexagon preprint \texttt{2701.00887v1} (Jan.\ 2027).

\bibitem{BenDaniel26Complexity}
S.~Ben Daniel, \emph{The complexity of causal distance between randomized computations}, \texttt{arXiv:2612.12708} (Dec.\ 2026); also Preprints.org \texttt{doi:10.20944/preprints202612.0924.v1}.

\bibitem{BenDaniel26Cubics}
S.~Ben Daniel, \emph{Cubic Boolean programs and the causal distance between computations}, Preprints.org \texttt{doi:10.20944/preprints202612.0817.v1} (Dec.\ 2026).

\bibitem{BenDaniel26Ranks}
S.~Ben Daniel, \emph{Causal distance: ranks, cuts, counting and queries}, Preprints.org \texttt{doi:10.20944/preprints202612.0911.v1} (Dec.\ 2026).

\bibitem{BenDaniel26Quadratics}
S.~Ben Daniel, \emph{Causal distance for quadratic programs: normal form, exact packing and martingale energy}, Preprints.org \texttt{doi:10.20944/preprints202612.0949.v1} (Dec.\ 2026).

\bibitem{HaramatyShpilka10}
E.~Haramaty and A.~Shpilka, \emph{On the structure of cubic and quartic polynomials}, in Proc.\ STOC 2010, pp.~331--340, 2010.

\bibitem{MoshkovitzZhu26}
G.~Moshkovitz and D.~G.~Zhu, \emph{Schur complements for tensors and multilinear commutative rank}, \texttt{arXiv:2603.11038} (Mar.\ 2026).

\bibitem{Vershik17}
A.~M.~Vershik, \emph{The theory of filtrations of subalgebras, standardness, and independence}, Russian Math.\ Surveys \textbf{72} (2017), 257--333.

\end{thebibliography}
\end{document}